\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfstartview=FitH}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\1}{\mathbf 1}

\newcommand{\p}{\partial}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\pf}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\result}[2]{\makebox[.49in][l]{\hyperref[#1]{\ref*{#1}}}\pf{#2}}
\newcommand{\proofat}[1]{\phantomsection\label{#1}}
\newcommand{\opening}{\maketitle\advance\abovedisplayskip by -1pt\advance\belowdisplayskip by -1pt}
\newcommand{\front}{{\small\tableofcontents}\vspace{-8pt}\section*{Table of results}\nobreak}
\newcommand{\restable}{\noindent\small\renewcommand{\arraystretch}{1.25}\setlength{\tabcolsep}{5pt}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcommand{\headrow}{\toprule\textbf{Hypotheses}&\textbf{Conclusion}&\makebox[.49in][l]{\textbf{Result}}\textbf{Proof}\\\midrule}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{28 December 2026}

\newcommand{\Fam}{\mathcal F}
\newcommand{\KL}{D}
\newcommand{\rankt}{\operatorname{trk}}

\newcommand{\br}{\bigotimes}
\newcommand{\Rec}{\mathcal R}
\newcommand{\cx}{\operatorname{conv}}

\title[The information cost of joint objectives]{The information cost of joint objectives\\ with prescribed marginal laws}
\hypersetup{pdftitle={The information cost of joint objectives with prescribed marginal laws}}
\subjclass[2020]{Primary 60E15, 49Q22. Secondary 94A17, 05B35, 90C27}
\keywords{optimal transport, entropy, tropical rank, maximal leakage, matroid bases, dependence uncertainty}
\usepackage{tikz}
\definecolor{inkfig}{HTML}{14374E}
\definecolor{gainfig}{HTML}{037B77}
\definecolor{cutfig}{HTML}{AD4C25}
\hypersetup{pdftitle={The information cost of joint objectives with prescribed marginal laws},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
Given an arbitrary joint law, we seek another with the same marginals
which preserves the expectations of a family of rewards from below.
We determine the least uniform bound on the relative entropy to
independence, and the exact loss at every smaller budget.
The answer uses the probability that independent recombination of
optimal records remains optimal after additive prices. Finite lists
of records suffice for arbitrary measurable rewards with integrable
marginal bounds. For two observations the answer at zero loss is
the logarithm of the largest tropical rank of a mixture. The same
rank gives the sharp size of a list for simulating all priced
conditional choices. For symmetric rewards satisfying the common
four-point condition on \(k\) observations, one coupling attains
all the bounds computed after pooling the marginals and uses at
most \(\log(k^k/k!)\) nats. This is sharp, with a rigidity statement
for finite records.
\end{abstract}
\opening

\front
{\restable
\begin{tabularx}{\linewidth}{@{}L{.279\linewidth}YL{.17\linewidth}@{}}
\headrow
Arbitrary families, any number of observations&
Exact loss at every information budget from independent recombination of finite lists.&\result{main}{mainp}\\
All measurable rewards under the stated envelopes&
Finite reduction with the original marginals restored. Every finite budget admits a minimizing law.&\result{finite}{finitep}\\
A quantitative test on \(n\) records&
Uniform error at every price and temperature, and a characterization of finite information cost.&\result{codes}{codesp}\\
Two observations, no symmetry or order&
Worst regularization loss from maximal leakage. Tropical rank gives the exact zero-loss budget.&\result{two}{twop}\\
All measurable tests of an output&
Information for preserving its entire law, with a finite rank test for two sources.&\result{report}{reportp}\\
Single observation given the rest&
Smallest common list size over all prices and precisions. Bounds on every cut of a joint law.&\result{list}{listp}\\
Compatible symmetric rewards&
One entropy-bounded optimizer of all the pooled problems for measurable data. Sharp constant.&\result{pooled}{pooledp}\\
Finite alphabet at the sharp constant&
Partition into equally frequent classes and a uniform permutation of the classes.&\result{rigid}{rigidp}\\
\bottomrule
\end{tabularx}}
\medskip
\section{How much dependence is necessary?}
Suppose a decision has several possible rewards. The entire table of
responses to subsequent decisions can itself be one observation.
We know the individual distributions, and we are free to change the
dependence. How close to independence can we get while preserving
all rewards simultaneously?

Write \(P_i\) for the marginal laws of a joint law \(P\) on
\(E_1\times\cdots\times E_k\), \(k\ge2\). Put
\[
 P^\circ=\br_i P_i,\qquad I(P)=\KL(P\Vert P^\circ).
\]
We use natural logarithms, and take relative entropy to be infinite
without absolute continuity. The observations take values in standard
Borel spaces. Each reward \(f\) in a nonempty family \(\Fam\) is
real and Borel. We allow a bound
\[
              |f(x)|\le c_f+\sum_i w_{fi}(x_i),
\]
with finite nonnegative Borel functions. Only input laws integrating
the respective bounds for every \(f\) are considered.
For \(b\ge0\) define
\begin{equation}\label{risk}
 \Rec_b=\sup_P\ \min_{\substack{Q_i=P_i\\ I(Q)\le b}}\
                       \sup_{f\in\Fam}(\E_P f-\E_Q f).
\end{equation}
Thus the comparator is a \emph{single} joint law \(P\). A competitor
which chooses its own best dependence for each reward separately
can have a strictly larger advantage. The inner minimum in
\eqref{risk} is attained. The outer supremum is nonnegative by
taking point masses.
\medskip

\noindent\emph{An example.}
On two copies of \(n\) symbols let the reward be one for equality
and zero otherwise. Preserving the perfectly matched uniform law
requires \(\log n\) nats. After one independently resamples each
coordinate, equality survives with probability \(1/n\). This
reciprocity holds for every reward family once one optimizes over
linear combinations, prices and the original optimal records.
With \(k\) observations, a common uniform symbol instead costs
\((k-1)\log n\). In the sharp pooling example the observations
must all be \emph{different}. Its cost is only \(\log(k^k/k!)\),
even if each symbol encodes arbitrarily many different measurements.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.55cm,y=.55cm,font=\small]
\node[inkfig] at (1.5,3.83){Two equal symbols};
\foreach \p in {0,1,2}{\fill[gainfig] (\p,2-\p) rectangle (\p+1,3-\p);}
\draw[inkfig,thin] (0,0) grid (3,3);
\foreach \p in {0,1,2}{
\node[white] at (\p+.5,2.5-\p){$\scriptstyle1/3$};
\node[left] at (0,2.5-\p){\the\numexpr\p+1\relax};
\node[below] at (\p+.5,0){\the\numexpr\p+1\relax};}
\node[right,align=left] at (3.4,1.5){$3$ of $9$\\cost $\log 3$};
\begin{scope}[xshift=5.55cm]
\node[inkfig] at (3,3.83){Three distinct symbols};
\foreach \p/\a/\b/\c in {0/1/2/3,1/1/3/2,2/2/1/3,3/2/3/1,4/3/1/2,5/3/2/1}{
\foreach \n/\h in {\a/2,\b/1,\c/0}{
\ifcase\n\or\def\col{inkfig}\or\def\col{gainfig}\or\def\col{cutfig}\fi
\fill[\col] (\p+.06,\h+.04) rectangle (\p+.94,\h+.96);
\node[white] at (\p+.5,\h+.5){\n};}}
\node[right,align=left] at (6.2,1.5){$6$ of $27$\\cost $\log(9/2)$};
\end{scope}
\end{tikzpicture}
\caption{Each green cell on the left or column on the right is one admissible record. Conditioning the independent uniform law on these records keeps every marginal uniform. The log density ratio on the support is constant, so its expectation equals the negative logarithm of the independent success probability.}
\end{figure}

\subsection*{Earlier comparisons}
The information constraint in transport is studied, for example,
by Bai, Wu and \"Ozg\"ur \cite{BWO}. Lapidoth and Pfister
\cite{LP} minimize R\'enyi divergence over product distributions.
We use the order-infinity version inside a supremum over exponential
tilts. Maximal leakage \cite{Issa}, tropical rank \cite{DSS} and
simulation with shared randomness \cite{Doolittle} have independent
definitions. The results below identify their roles in the same
optimization. We use ordinary entropy duality on finite tables.
The reduction to these tables is important in \eqref{risk}, where
the original law may be singular and the reward discontinuous.

\section{Recombination of optimal records}
Fix nonempty finite subsets \(A_i\subset E_i\) and put \(A=\prod_i A_i\).
Choose any finite convex combination \(h\) of the rewards, and real
functions \(u_i\) on \(A_i\). Write
\[
 g(x)=h(x)-\sum_i u_i(x_i),\qquad
 L(x)=\max_A g-g(x),\qquad C=\{x\in A:L(x)=0\}.
\]
A price changes the choice of optimal records but does not change
an expected comparison at fixed marginals. Take any probability
\(P\) supported on \(C\). For \(s>0\) define
\begin{equation}\label{tests}
 c_s=\inf \E_{P^\circ}\exp(-sL),\qquad
 c_\infty=\inf P^\circ(C),
\end{equation}
where both infima run over all the choices just described. To form
one draw from \(P^\circ\), draw \(k\) independent records from \(P\)
and take one different coordinate from each.
By monotonicity and testing any fixed finite choice,
\(c_s\downarrow c_\infty\) as \(s\to\infty\).

\Needspace{12\baselineskip}
\begin{maintheorem}\label{main}
For arbitrary families as in \eqref{risk},
\begin{align}
  \sup_P\min_{Q_i=P_i}
       \left\{I(Q)+s\sup_{f\in\Fam}(\E_Pf-\E_Qf)\right\}
      &=-\log c_s,\qquad s>0, \label{reg}\\
                   \Rec_b&=\sup_{s>0}\frac{-\log c_s-b}{s}.
                                                    \label{curve}
\end{align}
A positive part can be put inside the last supremum, since its argument is at least \(-b/s\). The least
budget giving simultaneous weak improvement for every original
law is
\begin{equation}\label{bexact}
                         b_*=-\log c_\infty .
\end{equation}
For a single payoff this is the worst, over marginal choices, of
the smallest information among its optimizers, using infinity if no optimizer exists. For finite alphabets
and a finite family the infima in \eqref{tests} are attained.
One may in addition require, with \(W=\exp(-sL)\) or
\(W=\1_C\), that
\begin{equation}\label{balance}
          \E_{P^\circ}[W\mid X_i]=\E_{P^\circ}W
                     \quad\text{for every }i .
\end{equation}
At such a minimizer the law with density \(W/\E_{P^\circ}W\)
relative to \(P^\circ\) solves the penalized comparison for the
selected mixture, or the least-information optimal transport for
that mixture when \(s=\infty\).
\end{maintheorem}

In \eqref{reg} the infimum is understood in the extended sense if
the family is unbounded. A finite value has an attaining law, by
the compactness argument below. At a price test, \(P\) need only
be optimal for the mixture. It need not optimize the component
rewards separately.

\subsection{The finite calculation}
\begin{proof}[Proof of Theorem~\ref{main} for finite data]\proofat{mainp}
For a fixed \(P\), finite minimax interchanges the probability
weights on the rewards and the choice of \(Q\). This holds on
each compact information sublevel and with the entropy penalty.
For a single mixture \(h\) we must compute
\[
 \max_\mu\left\{s\max_{\pi_i=\mu_i}\E_\pi h-
        \max_{Q_i=\mu_i}(s\E_Qh-I(Q))\right\}.
\]
All maxima exist. Optimal values are continuous in the marginals.
Indeed couple each old coordinate to its new marginal with the
least probability of change, then apply the resulting kernels to a
chosen joint law. Entropy on finite alphabets is continuous.

For the lower bound on the displayed value take any test in
\eqref{tests}. For those marginals, \(s(\E_Ph-\E_Qh)=s\E_QL\).
The entropy variational formula gives
\[
                 I(Q)+s\E_QL\ge-\log\E_{P^\circ}e^{-sL}.
\]
Equality holds for the indicated density exactly when its marginals
agree, which is \eqref{balance}.

For the reverse inequality choose maximizing marginals, deleting
zero entries, and an optimal \(\pi=P\) for the first maximum.
The second maximum has a strictly positive optimizer, since mixing
a zero cell with the positive product law has infinite positive
entropy derivative. By Lagrange multipliers its density relative
to \(P^\circ\) is proportional to \(e^{sg}\) for some additive
prices. Equivalently, the maximum difference equals
\begin{equation}\label{price}
 \max_{P,u}\left\{s\E_Pg-\log\E_{P^\circ}e^{sg}\right\},
\end{equation}
with \(u\) restricted to the active supports. The normalized
exponential has the required marginals.

Now keep these prices fixed and move \(P\) towards a single record
\(x\) from the active product. The derivative of the logarithm
in \eqref{price} is zero. Indeed, each marginal derivative is
integrated against the constant conditional mean of the normalized
density. Thus \(g(x)\le\E_Pg\) for every \(x\). This proves the
contact condition and identifies \eqref{price} with \(-\log c_s\).
The optimization over mixtures is compact for a finite family.

For \(s=\infty\) the cost for a single payoff at fixed marginals
is the minimum information among optimal laws, by letting the
penalty for loss tend to infinity on a compact set. One can
also take this limit directly in the minimizing tests. Choose a
subsequence with the same finite active product and the same
contact set, and let the probabilities tend to \(P\). Keep any
one set of prices and mixture producing that contact set.
The limiting hard survival is at most the limit of the soft
survivals and hence equals \(c_\infty\). The soft mass outside
the contact set therefore tends to zero. Passing to limits in
\eqref{balance}, integrated against each singleton of positive
limiting mass, proves the hard assertion.

Finally use the scalar multiplier for \(I(Q)\le b\). For \(b>0\)
the product law gives strict feasibility. A positive multiplier is
\(1/s\), yielding \eqref{curve} after taking the supremum over
\(P\). The zero multiplier is obtained by a limit at infinity.
For \(b=0\) let \(b\) decrease to zero and use compactness, or
use the tangent at \(s=0\) of the penalized value for a fixed
input. Formula~\eqref{bexact} follows by monotonicity of
\(-\log c_s\). The finite proof is complete.
\end{proof}

\subsection{Measurable records and singular dependence}
\Needspace{9\baselineskip}
\begin{theorem}\label{finite}
Both worst values in \eqref{reg} and \eqref{curve} are suprema of
the corresponding finite restrictions, using finitely many rewards.
In particular a uniform guarantee on finite data holds with the
same budget on general data, including at its boundary.
\end{theorem}
\begin{proof}\proofat{finitep}
For fixed marginals and a finite information bound the densities
relative to the product measure form a weakly compact subset of
\(L^1\), by uniform integrability and lower semicontinuity.
Payoffs under the stated envelopes act continuously on this set.
For unbounded payoffs truncate first. The tails of any sum of the
one-coordinate bounds are uniformly integrable under all couplings,
by splitting at \(1/k\) of the truncation level and using marginal
integrability. Thus the minimum in \eqref{risk} exists, and a
uniform bound for each finite subfamily gives one law for the whole
family by compactness. For the penalized comparison retain one fixed
payoff in every finite subfamily. Its integrable envelope gives a
common entropy bound whenever the penalized targets are bounded
above. This also proves the needed compactness for \eqref{reg}.

Fix a finite family and an arbitrary \(P\). Draw \(n\) independent
complete records under \(P\). On their empirical joint law use a
finite guarantee and average the resulting laws \(Q\) over the data,
writing \(Q_n\) for that average. The choice is measurable. One can
work on the fixed product of \(k\) sets of \(n\) indices with uniform
marginals. Duplicate values split into these indices by independent
uniform choices conditional on each value, preserving relative
entropy. Compact minimization with continuous dependence on finitely
many table entries admits a measurable choice, for instance by
successive coordinate minimizations among optimizers.

The averaged law has precisely the original marginals. Let \(M_n\)
be the expectation of the product of the empirical marginals.
With probability \((n)_k/n^k\) the chosen row indices are distinct,
where \((n)_k=n(n-1)\cdots(n-k+1)\) for \(n\ge k\). In this case
the result has law \(P^\circ\). Thus \(M_n\to P^\circ\) in total
variation. Joint convexity of entropy gives
\[
          \KL(Q_n\Vert M_n)\le\E I(Q_{\rm empirical}).
\]
In the penalized version the supremum of expected shortfalls is
bounded by the expectation of the empirical supremum. The sum
of the two bounds with multiplier \(s\) is the required finite
guarantee. In both versions these relative entropies are bounded.

Here the moving reference cannot be replaced by \(P^\circ\) at
a fixed \(n\). Take a setwise cluster point of \(Q_n\) in the
compact space of finitely additive probabilities. For each bounded
measurable \(v\), the variational inequality
\[
         Q_n v-\log M_n(e^v)\le\KL(Q_n\Vert M_n)
\]
passes to the limit along a subnet on which the right side converges.
Testing multiples of indicators shows uniform absolute continuity
of the limit with respect to \(P^\circ\), hence countable additivity.
Taking the supremum over \(v\) gives the required entropy bound
with reference \(P^\circ\). Pass the reward comparisons by truncation
as before. The other direction follows by restricting to finite
supports. This proves the theorem and completes Theorem~\ref{main}.
\end{proof}

\subsection{Computing the constants from products}
For a positive probability table \(T\) put
\[
      J_\infty(T)=\min_{q_1,\ldots,q_k}
               \max_x\log\frac{T(x)}{\prod_i q_i(x_i)} .
\]
This is the product approximation by order-infinity divergence,
as in \cite{LP} for two variables. On any finite product,
\begin{equation}\label{infproduct}
       -\log c_s=\sup_{h,a} J_\infty(T_{h,a}),\qquad
       T_{h,a}(x)=
        \frac{e^{s h(x)}\prod_i a_i(x_i)}
             {\sum_y e^{s h(y)}\prod_i a_i(y_i)} ,
\end{equation}
where \(a_i\) range over strictly positive weights and \(h\) over
finite mixtures. Indeed in \eqref{price} take \(a_i=P_i e^{-s u_i}\).
For fixed \(a\) the expression becomes
\(\E_P\log T_{h,a}+\sum_i H(P_i)\), with \(H\) the Shannon entropy.
Replace each entropy by its infimum of cross-entropies and interchange
the maximum over \(P\) and the convex minimization, giving
\eqref{infproduct}. One can first keep all \(q_i\) bounded below by
\(\epsilon\) and then let \(\epsilon\downarrow0\), since mixing the
minimizing marginals with a small uniform mass costs uniformly little.
The full-support restriction on \(P\) is removed by continuity.
For general spaces take the supremum over finite products as well.

\Needspace{9\baselineskip}
\begin{theorem}\label{codes}
Restrict \(P\) in \eqref{tests} to uniform lists of \(n\) records,
allowing repetition. The restricted infimum exceeds the unrestricted
one by at most \(1-(n)_k/n^k\) for \(n\ge k\), uniformly in \(s\)
including infinity. Only \(n\) symbols per coordinate and \(n^k\)
payoffs in a mixture are needed for these tests.

Let \(r\) be the supremum of the lengths of lists in a contact set
for which taking the \(k\) coordinates from any \(k\) distinct list
positions always leaves the contact set. Then \(b_*<\infty\) if
and only if \(r<\infty\). For finite \(r\),
\[
 \log\frac{r}{\binom k2}\le b_*
                  \le (k-1)\log r+k\log k-(k-1)\log(k-1).
\]
\end{theorem}
\begin{proof}\proofat{codesp}
Sample the list independently under any competing contact law.
Unless indices coincide, recombination has the original independent
probability. The test integrand lies in \([0,1]\).
Restrict to the coordinate projections of the list, retaining the
same maximum. Modulo constants the payoff table has dimension at
most \(n^k-1\), so Carath\'eodory gives the mixture bound.

For a list in the definition of \(r\), survival requires an index
collision and is at most \(\binom k2/r\) at length \(r\).
Conversely, take a Poisson number of independent contact records
with mean \(t\). Delete one position for each surviving ordered
recombination with distinct indices. At least \(t-t^k p\) positions
remain in expectation, where \(p=P^\circ(C)\). This is at most
\(r\). Take \(t=kr/(k-1)\) to obtain the result.
\end{proof}

Both coefficients of \(\log r\) are necessary. Reward equality of
the first two symbols on \(n\) points and take the other alphabets
singletons to obtain \(b_*=\log n\) and \(r\) of order \(n\).
Reward joint equality of all \(k\) uniform symbols to force
\(b_*=(k-1)\log n\), since total correlation is at most the sum
of all but the largest marginal entropy. A list with \(k-1\)
copies of each constant tuple is allowed. Conversely no tuple
can occur \(k\) times. For the joint equality reward all nonconstant
contact tuples lie in the product of the individual maximizing sets
of the negative prices. In fact they must attain the unconstrained
sum of the best negative prices, since the reward is nonnegative.
That product then lies in the contact set. So at most \(k-1\)
list entries can be nonconstant and \(r\le (k-1)(n+1)\). For
the first example, two equal first symbols in a list of length
at least \(k\) allow a surviving recombination with the second
symbol of the other record. Thus \(r=n\) there for \(n\ge k\).

\section{Two observations and the cost of a list}\label{sec:two}
For a finite matrix \(A=(a_{xy})\), let \(\rankt A\) be the largest
order of a square submatrix with a unique maximum-weight perfect
matching. This is tropical rank in the maximum convention
\cite{DSS}. On arbitrary sets take the supremum over finite
submatrices. For a family on two spaces write
\[
          r=\sup_{h\in\cx\Fam}\rankt(h(x,y)).
\]
For \(s>0\) and a probability \(q\) of finite support on the columns,
define the channel
\[
       K_{s,q}(y\mid x)=
       \frac{q(y)e^{s h(x,y)}}{\sum_z q(z)e^{s h(x,z)}} .
\]
The logarithm of the sum of the column maxima is the maximal
leakage of a finite channel with full input support \cite{Issa}.

\Needspace{12\baselineskip}
\begin{maintheorem}\label{two}
For two observations,
\[
       \frac1{c_s}
       =\sup_{h\in\cx\Fam,q}\sum_y\sup_x K_{s,q}(y\mid x),
                  \qquad b_*=\log r .
\]
Either observation can index the rows. In particular a finite
uniform budget exists exactly when the tropical ranks of all
finite mixtures are bounded.
\end{maintheorem}
\begin{proof}\proofat{twop}
For fixed column tilt \(q\), the table in \eqref{infproduct} is
\(\rho(x)K_{s,q}(y\mid x)\) with arbitrary positive row law \(\rho\).
For a proposed column distribution \(v\), minimizing the dominating
ratio over its row distribution gives
\[
              \sum_x \rho(x)\max_y K_{s,q}(y\mid x)/v(y).
\]
Maximize over \(\rho\) and minimize over \(v\). Interchange the
two by convex minimax as in \eqref{infproduct}. The result is the
sum of the column maxima. Taking finite restrictions gives the first
formula also for infinite alphabets.

Here is the connection with the rank. For any real column shifts,
distinct unique row winners give a square submatrix with a unique
maximizing permutation. Conversely put a uniquely optimal matching
on the diagonal. We can find shifts \(u\) for which
\[
                  a_{ii}+u_i>a_{ij}+u_j\quad(i\ne j).
\]
Indeed every directed cycle with weights \(a_{ii}-a_{ij}\)
has positive length. Subtract a fixed small positive number from
each edge and take shortest path distances from an added source.
Suppress any unwanted columns by their prices.
Taking \(q_j\) proportional to \(e^{s u_j}\) on the selected columns
and letting \(s\to\infty\) gives the lower bound \(r\) for the
limiting sum.

For the upper bound couple all rows by one list of independent
rate-one exponentials \(T_y\), selecting the least
\(T_y/(q(y)e^{s h(x,y)})\) in row \(x\).
This is the exponential race, equivalently the Gumbel maximum
construction \cite{Gumbel}. Given the exponentials it is a single
set of column shifts and ties have probability zero on a finite
array. At most \(\rankt A\) distinct winners occur. The probability
that a column occurs is at least its largest row probability.
Sum and take finite restrictions to finish the proof.
\end{proof}

\subsection{Keeping the entire distribution of a response}
Let \(T:E_1\times\cdots\times E_k\to Z\) be a Borel map into a
standard Borel space. The following criterion permits every later
measurable objective of the \emph{joint} output, with no sign or
convexity condition on the objective.

\begin{corollary}\label{report}
The least uniform budget for preserving the law of \(T\) exactly,
as well as all the original marginals, is \(-\log c_\infty\)
in \eqref{tests}, using as payoffs arbitrary real assignments to
the distinct output values on each finite test. For \(k=2\) it is
\[
                 \log\sup_\psi\rankt(\psi(T(x,y))) ,
\]
where it suffices to take finite-range scores \(\psi\).
For a finite output space the loss \eqref{curve} with all
\([0,1]\)-valued scores of \(T\) gives the sharp uniform total
variation error at every smaller budget. The same is true on
standard Borel output spaces.
\end{corollary}
\begin{proof}\proofat{reportp}
Take all indicators of measurable output sets, including their
complements. Their supremal one-sided expectation difference is
total variation. At zero error every output probability is preserved.
Convex combinations of these indicators include every finite list
of assigned output heights after a positive rescaling and a common
translation, by the level-set decomposition. Neither operation
affects a contact set after repricing, or tropical rank.
\end{proof}

On a finite product this gives an exact decision procedure for
the two-observation case. Select rows, columns and a proposed
permutation. Introduce one variable per distinct output and a
shift per selected column. Require each selected diagonal entry
after permutation to exceed every other entry in its row by at
least one. These are linear inequalities. The price argument above
proves that the largest feasible order gives the answer. Exhaustive
selection here can be expensive. For instance \(T(x,y)=x+y\)
on two copies of \(\{1,\ldots,n\}\) has budget \(\log n\):
scoring just the output \(n+1\) exposes the reverse permutation.
For a report of \(x\) alone the budget is zero.

If a decision is made from the law of \(T\), its feasible distribution
and every criterion of that distribution are unchanged at this
budget. For approximate preservation any functional with modulus
\(\omega\) in total variation changes by at most
\(\omega(\Rec_b)\). The order of quantifiers matters here.
Changing the reporting map after the compression requires testing
the larger family, or taking the vector of reports as \(T\).

\subsection{Communication and arbitrary partitions of a record}
A channel from a context to an answer uses a list of size \(r\)
if a random ordered list of \(r\) possible answers can be generated
independently of the context and the answer can then be selected
from that list using the context and the shared randomness.
This is exact simulation by one of \(r\) messages. For finite sets
the channels are precisely the convex hull of deterministic channels
with at most \(r\) outputs. We use a conditional assertion up to
null sets of the context law on general spaces.

\Needspace{12\baselineskip}
\begin{maintheorem}\label{list}
For a finite score matrix the smallest list size sufficient for
all \(K_{s,q}\) is its tropical rank. The same assertion is true for
deterministic maximization after arbitrary column shifts, allowing
a choice at ties.

For a family on \(k\) spaces and a nonempty proper subset \(S\)
of coordinates, let \(r_S\) be the supremum over mixtures of
tropical rank on the cut \(S\mid S^c\), treating each side as
one observation. With \(r_i=r_{\{i\}}\), one has
\begin{equation}\label{tree}
                     b_*\le \min_j \sum_{i\ne j}\log r_i.
\end{equation}
If \(b_*<\infty\), every \(P\) admits a dominating law \(Q\)
of the same marginals with \(I(Q)\le b_*\) and all the following
properties simultaneously.
\begin{enumerate}
\item On every cut of finite rank, the conditional law of either
side given the other uses a list of size \(r_S\).
\item For each set \(T\) of \(l\ge2\) coordinates whose singleton
ranks are finite, with \(M_T=\br_{i\in T}P_i\),
\begin{equation}\label{moment}
        \int\left(\frac{dQ_T}{dM_T}\right)^{l/(l-1)}dM_T
              \le\min_{j\in T}\left(\prod_{i\in T\setminus\{j\}}
                                                 r_i\right)^{1/(l-1)}.
\end{equation}
\end{enumerate}
The conclusion also applies to a prescribed vector of simultaneous
maxima, whenever there are joint laws approaching that vector at
the same marginals and some common finite information bound.
\end{maintheorem}

\begin{proof}\proofat{listp}
The exponential construction proves the list upper bound.
A channel with lists of size \(r\) has sum of column maxima at most
\(r\), so the uniquely optimal matching gives the converse at
large \(s\). At deterministic ties use an arbitrarily small generic
perturbation on the finite array.

On a finite product, delete zero-mass symbols and minimize information
under the required lower bounds on rewards. For a finite list
we can first relax its bounds by \(\epsilon>0\).
A small mixture with the product law is positive and strictly
feasible. The entropy minimizer is positive and, by the
multiplier rule, has mass function
\begin{equation}\label{gibbs}
        Q_\epsilon(x)\ \propto\
         \exp\{\textstyle\sum_j t_j f_j(x)\}\prod_i a_i(x_i),
                                  \qquad t_j\ge0.
\end{equation}
Thus on each cut its conditional channel has exactly the form
already considered, with column weights absorbing the individual
fields. A zero sum of multipliers gives independence. For a finite
input and output space the list constraint on the joint law is
closed, by compactness of the convex hull of deterministic channels.
Pass to the limit as \(\epsilon\downarrow0\). The same assertions
hold for arbitrary families by compactness on taking finite
subfamilies.

A conditional law using \(r\) candidates has a common dominating
measure of mass \(r\), the expected counting measure of the list.
The same list size suffices when conditioning on less information
from the opposite side, by averaging the selection rule. In finite
notation, if \(K\) is such a conditional channel and \(p\) its
output marginal, then
\begin{equation}\label{lr}
          \E_Q\frac{K(Y\mid X)}{p(Y)}
              =\sum_y\frac{\E_X K(y\mid X)^2}{p(y)}
              \le\sum_y\sup_x K(y\mid x)\le r .
\end{equation}
Order \(T\) with \(j\) first. The density relative to \(M_T\) is
the product of \(l-1\) such ratios. Under \(Q_T\) apply H\"older
to its power \(1/(l-1)\), giving \eqref{moment}. Taking logarithms
before averaging and using Jensen gives \eqref{tree} on finite
sets and hence everywhere by Theorem~\ref{finite}.

We give the details of passing the list assertion to Borel spaces.
By Theorem~\ref{main} a feasible law \(Q_0\) with finite information
is available. Fix finitely many rewards and approximate each
coordinate by increasing finite Borel partitions generating its
sigma field. Choose one representative per cell, independently
with the marginal conditional law in the cell. For bounded rewards
\(f\), the resulting finite tables pulled back to the product can
be made to converge to \(f\) in \(L^1(P^\circ)\). Indeed the
expected error is at most twice the error of the corresponding
conditional expectation. Choose representatives controlling the
sum of the errors. For integrable envelopes first map the marks
where an envelope exceeds a cutoff to a fixed point. The change
is uniformly integrable under the given marginals and tends to
zero in expectation uniformly over couplings. Apply the construction
to the resulting bounded payoffs. At every stage the tables are
restrictions of the original scores, with possible duplicates,
so ranks cannot increase.

On each finite array use the rounded law of \(Q_0\) as competitor
and choose a least-information improvement as above. Lift within
cells by independent marginal kernels. Its information is at most
\(I(Q_0)\) by data processing and the lift preserves the list
properties, since one can draw the output refinements using extra
shared randomness. The comparison transfers to the original scores:
bounded errors small in \(L^1(P^\circ)\) are small uniformly on a
fixed information sublevel, by uniform integrability of the densities.
For increasing truncation levels take successive limits, first in
the partition and then in the cutoff. The compact set argument
for finitely many rewards then gives the conclusion for arbitrary
families provided the list constraints are closed.

To verify closedness embed the two standard Borel spaces as Borel
subsets of compact metric spaces. A law with the prescribed list
size has a lift to context, list, index and answer, with context
independent of the list and the answer equal to the indexed entry.
One may keep just these variables by disintegrating the selection.
The constraints are weakly closed on the compact ambient spaces,
and marginalization is continuous. In a limit replace any candidate
outside the original answer space by a fixed valid answer. It
cannot have been selected with positive probability. This proves
closedness for setwise convergence as well. Inequality \eqref{moment}
passes by finite partition tests, or by lower semicontinuity of
the integral of a convex function of the density. The last assertion
follows by compactness and then using a feasible limiting law
as the comparator.
\end{proof}

The list assertion is an information bound. It charges the message
but leaves the cost of finding the individual winners separate.
The following two finite calculations give quantitative versions
with different kinds of access to the payoff.

\subsection{Approximate lists}
For a finite matrix \(A\) let \(D_{r+1}\) be the largest difference
between the best and second best permutation scores in an
\((r+1)\)-square submatrix, counted as zero if none exists.
Let \(e_r\) be the worst over column shifts of the smallest
maximum row loss from restricting all rows to one list of \(r\)
columns. Then
\begin{equation}\label{approx}
 \frac{D_{r+1}}{r+1}\le e_r\le D_{r+1}.
\end{equation}
For the lower bound use the shift construction in Theorem~\ref{two}.
Every nontrivial cycle costs at least \(D_{r+1}\), so a margin
\(D_{r+1}/(r+1)\) is feasible on the winning diagonal.
For the upper bound pick a winner of any row and then keep adding
a winner of a row losing more than \(D_{r+1}\) relative to its
unrestricted maximum. If \(r+1\) choices were needed, the chosen
rows and columns would give a maximizing diagonal with every entry in the strict lower triangle losing more than
\(D_{r+1}\) against the diagonal entry in the same row. Every other permutation
uses such an entry, a contradiction. Maintaining the current row
values takes at most \(r+1\) scans, given a valid tolerance.

Apply this construction after the exponential perturbations.
The resulting channel has lists of size \(r\) and total variation
error at most \(1-\exp(-sD_{r+1})\) in every row.
Indeed if the leading perturbed score beats the next by more than
the tolerance then the winner is retained. For exponential clocks
of rates \(p_i\) normalized to sum one, the probability of a lead
of that size in log coordinates is
\(\sum_i p_i/[p_i+(1-p_i)e^{sD_{r+1}}]\), by integration over the
first ringing time. This is at least \(e^{-sD_{r+1}}\).

\section{Pooling without a continuity hypothesis}\label{sec:pool}
Let all alphabets be one standard Borel space and all rewards
symmetric. For any \(k-2\) fixed marks \(W\) and four more marks
\(a,b,c,d\), repetitions allowed, form
\begin{equation}\label{plucker}
 h(W,a,b)+h(W,c,d),\quad
 h(W,a,c)+h(W,b,d),\quad
 h(W,a,d)+h(W,b,c).
\end{equation}
We say the family is compatible if the same two positions maximize
these three sums for all its members at this test. The positions
can vary between tests. For \(\nu=\sum P_i\), a pooled competitor
is any random \(k\)-tuple whose expected counting measure is \(\nu\).
Let \(U_h(\nu)\) denote the supremum of its expected reward.

\Needspace{12\baselineskip}
\begin{maintheorem}\label{pooled}
For every compatible family, with the marginal bounds of
\S1, and any prescribed named marginals, one coupling \(Q\) satisfies
\[
       \E_Qh=U_h(\nu)\quad(h\in\Fam),\qquad
       I(Q)\le L_k:=\log(k^k/k!).
\]
It can simultaneously use at most \(k\) candidates for every
one-coordinate conditional law. In particular the left side of
\eqref{moment} is at most \(k\) on every subtuple of size at least
two. The information constant, the list size and the exponent
in the full-tuple bound are all sharp uniformly.
Conversely, simultaneous attainment for all named marginal data
forces compatibility.
\end{maintheorem}

This strengthens the finite and continuous comparisons of
\cite{Pooling,Joint}. The measurable statements there gave
approximation for the original named observations. A bounded
density construction for the pooled competitor under the average
marginal need not give a bounded density under the named marginals.
The difference is essential even on two symbols.

\subsection{The finite geometric argument}
We include the reduction to matroids. For each mark make
distinguishable copies with identical effects on a payoff.
On \(k\)-subsets of the copies the repeated maximum in
\eqref{plucker} is the tropical Pl\"ucker relation.
The bases maximizing such a function less any linear price are
the bases of a matroid, by the matroid subdivision theorem
\cite[Theorem 9]{OPS}. We will also use the integral intersection
theorem for two matroid base polytopes \cite{Ed}.

For a prescribed vector \(x\) of inclusion probabilities on
the copies let \(f^+(x)\) denote the maximum expectation on
\(k\)-subsets with these probabilities. An upper supporting affine
function gives a matroid of contacts with \(x\) in its base polytope.
Thus for two payoffs satisfying the relation, both separate maxima
can be attained at once by intersecting the two contact polytopes.
For a finite compatible family, the sum of any subfamily again
satisfies the relation. By induction the envelope of the sum
equals the sum of envelopes. Every optimizer of the sum attains
each optimum.

Use \(k\) copies of each active pair of a source and a mark and
spread its marginal probability equally on the copies.
Each separate envelope equals the pooled value. Indeed assign
each pooled occurrence of a mark to a source proportionally to
the mass of that mark there. Within each pair use uniform distinct
copy labels, possible since there are at most \(k\) occurrences.
Intersect the contact matroid of the sum with the partition matroid
requiring one occurrence per source. This gives the claimed common
attainment in the finite setting. Conversely, keep \(W\) constant
and let the remaining two sources draw uniformly from \(a,b\)
and \(c,d\) respectively. Named couplings can mix only the last
two pairings in \eqref{plucker}. The pooled problem permits the
first one as well. Every pairing of positive weight must maximize
for every payoff. Exclude each pairing in turn to prove necessity.

For the list size it suffices to consider any finite mixture \(h\),
and the matrix between one mark and the other \(k-1\) marks.
For any column shifts on the single marks, take a maximizing
\(k\)-tuple \(B\) after adding the shifts on \emph{all} entries.
Every unique winner \(z\) against any context \(W\) occurs in \(B\).
Indeed if not, exchange \(z\) between \(Wz\) and \(B\) by the
valuated basis exchange axiom \cite{DW}, using distinct copies.
The exchange cannot improve \(B\). Its other half would give an
equally good or better entry for \(W\), a contradiction.
The same argument shows that any fixed context of length \(k-l\)
has an optimal completion of length \(l\) drawn without replacement
from \(B\). Apply the exchange to an unmatched completion occurrence
and a fresh copy of the same optimizing basis, retaining the
previously matched occurrences in their intersection.
Thus a single priced tuple suffices for all lengths of completion.

\subsection{An independent transversal estimate}
For a finite rank-\(k\) matroid \(M\) with ground set split into
\(k\) source classes, suppose \(x\) belongs to the base polytope
and has mass one on each class. Draw one element per class
independently with probabilities \(x_e\).

\Needspace{7\baselineskip}
\begin{lemma}\label{trans}
The probability of a basis is at least \(k!/k^k\).
On deleting zero-mass elements, equality requires exactly \(k\)
parallel classes, with total probability \(1/k\) in each parallel
class from each source. These conditions also suffice.
\end{lemma}
\begin{proof}
Let \(B_M(z)=\sum_{B}\prod_{e\in B}z_e\) be the basis polynomial.
For \(x\) in the base polytope,
\begin{equation}\label{capacity}
              B_M(z)\ \ge\ \prod_{e:x_e>0}(z_e/x_e)^{x_e}.
\end{equation}
Here is a proof recalling the entropy method of \cite{AOV}.
Pass to the smallest face containing \(x\). The bases on it form
a matroid \(N\) by linear optimization on \(M\).
The maximum entropy basis law with means \(x\) on this face has
positive weights proportional to \(\prod_{e\in B}w_e\), with \(w>0\).
This follows by the multiplier rule, since \(x\) lies in the
relative interior. By log concavity of the matroid polynomial
\cite{BH}, \(B_N^{1/k}\) is concave on the positive orthant.
The tangent at \(w\), using homogeneity, gives
\[
       B_N(y)\le B_N(w)
             \left(k^{-1}\sum_e x_e y_e/w_e\right)^k .
\]
Use \(y_e=(w_e/x_e)\1_{\{e\in B\}}\).
Each basis probability is at most \(\prod_{e\in B}x_e\).
Thus entropy is at least \(-\sum x_e\log x_e\), and the
log-sum inequality proves \eqref{capacity}.

Write \(p(t)=B_M((x_e t_{i(e)})_e)\), using the source index \(i(e)\).
Then \(\inf_{t>0}p(t)/\prod_i t_i\ge1\). The coefficient of
\(\prod_i t_i\) is the desired probability. We give the capacity
step following the method of Gurvits \cite{Gur}. Complete log concavity
\cite{BH} is preserved under the nonnegative substitution and
successive differentiations and restrictions at zero.
For a homogeneous polynomial of degree \(j\) at one of these
steps, fix the other positive arguments and call the resulting
univariate polynomial \(v(t)\). Concavity of its \(j\)-th root
bounds it by \(v(0)(1+t v'(0)/(j v(0)))^j\) when \(v(0)>0\).
Minimizing the bound divided by \(t\) gives
\[
             v'(0)\ge ((j-1)/j)^{j-1}\inf_{t>0}v(t)/t .
\]
If \(v(0)=0\) use the limit at zero, and use factor one for \(j=1\).
Thus coefficient extraction preserves at least the product of these
factors, \(k!/k^k\).

For equality the entropy bound for \(N\) must be sharp, since
any strict excess multiplies the right side of \eqref{capacity}
by a fixed factor larger than one. All basis probabilities in \(N\)
are then \(\prod_{e\in B}x_e\), whence \(B_N(x)=1\) and
\(\nabla B_N(x)=\mathbf1\) on the active elements. The tangent
inequality for the root at \(x\) is sharp at \(\1_B\) for every
basis \(B\) of \(N\). It stays sharp along the segment, so the
gradient of \(B_N\) at \(\1_B\) is also \(\mathbf1\), by continuity
from the positive interior. For \(e\notin B\) this derivative counts
the possible single exchanges into \(B\). A unique such exchange
means \(e\) is parallel to its partner. Thus \(N\) is a product
of \(k\) parallel classes. The source-by-class mass matrix is
doubly stochastic and its permanent is the selection probability
for \(N\). Equality in the van der Waerden bound \cite{EG} forces
all entries \(1/k\).

Each source now meets every class of \(N\), so it spans \(M\).
If two members of one class of \(N\) were independent in \(M\),
there would be such a pair from distinct sources. Indeed if all
cross-source pairs were parallel then transitivity would give
parallelism of the entire class. Extend this pair greedily to a
basis of \(M\), adding one element from each remaining source.
This has positive probability and is not a basis of \(N\), contrary
to equality. The converse follows by counting permutations.
\end{proof}

\subsection{The sharp cost of common optimality}
\begin{proof}[Proof of Theorem~\ref{pooled}]\proofat{pooledp}
Fix the named marginals on a finite alphabet and a finite family.
Use the contact matroid of the sum of the rewards at the prescribed
split frequencies, as in the finite geometric argument. A transversal
attains all optima precisely when its expected payoff sum attains
the affine majorant. Thus a transversal law of the prescribed
frequencies attains all the bounds if and only if it is supported
on these contact bases. Minimize information among such laws.
More generally consider any finite matroid \(M\) with source classes
and feasible frequencies as in Lemma~\ref{trans}. On the set of its
transversal bases take a law of maximum entropy at these frequencies.
Its support is the set of vertices on the smallest face of the
transversal base polytope containing the frequency vector.

To apply Lemma~\ref{trans} to this support, observe that the
transversal base polytope is the base polytope of \(M\) intersected
with the source equations. This follows from matroid intersection
since the partition constraints are just those equations on a
rank-\(k\) base. Consequently its smallest face at \(x\) is the
intersection with the smallest base face at \(x\), by relative
interiority. Write \(N\) for the matroid of this base face.
The same argument works for all feasible \(x\).

Maximize the minimum information over all feasible \(x\) for this
fixed \(M\). The function being maximized is
\[
                \sum_i H(x|_{E_i})-
                \max_{\pi:\E\1_B=x}H(\pi)
\]
on the transversal base polytope, with \(E_i\) the source classes.
The maximum exists by continuity of both terms. For the second
one, at a boundary point any approaching sequence can be written
as a mixture of that point of weight tending to one and other
points in the polytope. This follows from the finite defining
inequalities. Mix representing laws to obtain lower semicontinuity,
and use compactness for the other direction.

At a maximizing \(x\) discard zero entries. Write the maximum entropy
law on its minimal face as \(\pi(B)\propto\prod_{e\in B}w_e\) on
the transversal bases of \(N\). The entropy envelope has differential
\(-\log w\) on the face, by the entropy multiplier rule. To see
this directly, for any tangent \(v\) choose signed coefficients
on its vertices with total zero representing \(v\), and perturb
the positive maximizing law by them. The resulting entropy
derivative is \(-v\cdot\log w\) and the supporting entropy bound
from the same weights gives the opposite inequality.
Stationarity thus says \(v\cdot\log(w/x)=0\) on every tangent.
Hence \(\pi\) is the independent product of the class marginals
conditioned on being a basis of \(N\). Its information is the
negative logarithm of that event's probability. Lemma~\ref{trans}
bounds this by \(L_k\), as required. Forgetting the extra copy
indices cannot increase information. In the opposite direction,
uniform independent copy indices given a selected tuple leave
information unchanged.

For arbitrary measurable records we give details because weak
convergence of the observations alone would not suffice.
First apply the finite result for a single reward in
Theorem~\ref{finite} at the hard budget \(L_k\).
For any marginal list, some coupling with this information bound
therefore attains the supremum of that reward. Indeed every
competitor can be improved to one in this compact sublevel.
Apply this also to \(k\) identical marginals \(\nu/k\).
The optimum there is precisely the pooled one by random permutation.

For a finite family take one representative per cell of a common
finite partition, using \(\nu/k\) to draw it. As the partitions
refine and separate points, bounded payoffs evaluated on the
representatives can be made to converge in \(L^1((\nu/k)^{\otimes k})\).
For clarity, independent replacements in each coordinate give
the conditional expectation estimate used in Theorem~\ref{list}.
For two unequal marks the probability of a cell collision tends
to zero. On the event of equal marks under the product measure,
the common value is almost surely an atom, and its conditional cell
probability tends to one. The independent and shared replacements
thus agree with probability tending to one under a suitable coupling.
The estimate also holds under the product of the named laws,
whose density is at most \(k^k\) relative to the common product.

Use this approximation on both the individual pooled optimizers
of information at most \(L_k\) and the lifted finite common
optimizer under the named marginals. The approximation errors vanish
by uniform integrability of the densities, with the envelope
truncation of Theorem~\ref{list} for unbounded rewards.
At each finite stage the shared replacement preserves compatibility,
and the rounded individual competitors give lower bounds on their
respective finite pooled optima. The lifted common optimizer thus
approaches all original pooled optima. Compactness, then the finite
intersection property, give a single attaining law of information
at most \(L_k\). Finally, the rank bound of \(k\) and the argument
in Theorem~\ref{list}, starting with this feasible law, add the
conditional list properties without increasing its information.

The number of distinct symbols on a \(k\)-tuple passes
\eqref{plucker}: each new symbol contributes a concave count
truncation on a separate class. Take all marginals uniform on
\(k\) symbols. Attainment forces a permutation. Its probability
under independence is \(k!/k^k\), giving the entropy lower bound.
The missing symbol is forced given the other entries and takes all
\(k\) values, requiring \(k\) candidates. For sharpness of the
integrability exponent, let source \(i\) choose \(i\) or \(i+1\)
cyclically with probabilities \(1-p,p\). Only the two full cyclic
choices can give permutations. Their probabilities are forced.
The rarer tuple contributes \(p^{k-(k-1)\alpha}\) to the integral
of the density to power \(\alpha\). This diverges for
\(\alpha>k/(k-1)\) as \(p\downarrow0\).
\end{proof}

\Needspace{9\baselineskip}
\begin{theorem}\label{rigid}
In the finite setting of Theorem~\ref{pooled}, the least information
among the common optimizers equals \(L_k\) precisely when the
active source and mark pairs can be partitioned into \(k\) classes
with mass \(1/k\) from every source in every class, such that
every common optimizer must use all the classes. In this case the
least-information optimizer chooses a uniform permutation of the
classes and draws independently within the assigned cells using
the prescribed conditional laws.
\end{theorem}
\begin{proof}\proofat{rigidp}
On a finite space finitely many tests cut out the common optimal
face, by taking a basis of their affine equalities. If the information
price is sharp, the maximizing-frequency argument above applies
at the given \(x\). Lemma~\ref{trans} forces the indicated partition
in the minimal contact matroid \(N\). Copies of one active pair belong
to the same parallel class. Indeed a permutation of its copies
preserves both the frequency vector and the minimal optimal support
of transversal laws. If two such copies belonged to different
classes, exchanging them in a supported transversal using the first
would repeat the class of a different source. This contradicts
invariance. Every feasible optimal law lies on this minimal support.
Conversely, under the asserted partition the product law gives
probability \(k!/k^k\) to using all classes, so no common optimizer
can have smaller information. The upper bound forces equality, and
equality in the entropy bound on an event requires conditioning the
product law on it. This is exactly the stated construction.
\end{proof}

\section{The remaining integrability problem}
Theorem~\ref{pooled} gives the sharp information price and critical
power for named observations. At the critical power the two
constructions in its proof give respectively
\((k^k/k!)^{1/(k-1)}\) and \(2\), while the upper bound is \(k\).
\Needspace{6\baselineskip}
\begin{question}
For compatible families and arbitrary named marginals, what is
the least uniform bound on
\(\int(dQ/dP^\circ)^{k/(k-1)}\,dP^\circ\) among common optimizers?
Does the uniform permutation example give the sharp bound at every
\(k\), also when the information cost is required to be at most \(L_k\)?
\end{question}

\Needspace{26\baselineskip}
\section*{Acknowledgment}
The author used ChatGPT for mathematical exploration, proof development,
literature searches, checking and preparation of the manuscript.

\end{document}